\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=25mm,top=21mm,bottom=23mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact covering deficits and exclusive residue classes for divisor families},pdfauthor={Chengyi Fang}}
\usepackage{titling}
\newtheorem{theorem}{Theorem}
\newtheorem*{lemma}{Lemma}
\newcommand{\Z}{\mathbb Z}
\title{Exact covering deficits and exclusive residue classes\\for divisor families}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{29 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Choose one congruence class for each nonunit divisor of \(3^a q r\),
where \(q,r\ge5\) are distinct primes. We determine the minimum number
of missed residues for every \(a\ge1\). The excess above the signed
independence-polynomial count is zero at height one, three at height two
and \(4\cdot3^{a-2}\) thereafter. The first three ternary digits force
the entire excess, and an explicit assignment attains it at every height.
More generally, for a family closed under nonunit divisors, we characterize
when all pairs with noncoprime moduli can be separated simultaneously.
A cycle on each prime support gives an optimizer whenever the criterion holds.
\end{abstract}

\section{The extremal function}

For \(N>1\), let \(u(N)\) be the minimum size of the complement in \(\Z/N\Z\) of one residue class for every divisor \(d>1\) of \(N\). Maximizing the number covered over subfamilies of these divisors gives the same quantity after taking the complement, since additional classes can only increase coverage. The Erd\H{o}s--Selfridge question asks whether \(u(N)=0\) for some odd \(N>1\). Here the period has three specified prime coordinates. Digit boxes in this setting go back to Berger, Felzenbaum and Fraenkel \cite{bff}. McNew and Setty study the corresponding maximal covered proportion and its relation to covering numbers \cite{ms}. The values \(u(315)=74\) and \(u(945)=191\) already appear in the literature and computational archives \cite{ozt,archive}.

\begin{theorem}\label{thm}
Let \(a\ge1\), let \(q,r\ge5\) be distinct primes, and put \(n=3^a,\ M=(n-1)/2,\ L=(n+1)/2\). Then
\[
 u(nqr)=Lqr-n(q+r)+M+D_a,\qquad
 D_a=\begin{cases}0&a=1,\\3&a=2,\\4\cdot 3^{a-2}&a\ge3.\end{cases}
\]
\end{theorem}
In particular \(u(9qr)=5qr-9q-9r+7\). The term before \(D_a\) is the signed independence-polynomial count of the gcd graph on nonunit divisors, scaled by \(nqr\). Indeed an independent set has pairwise disjoint prime supports. Summing over the partitions of each used support gives normalized coefficients \(1,-1,0,1\) in support sizes zero through three. Substitution of the prime weights \(M/n,1/q,1/r\) gives \(1-M/n-1/q-1/r+M/(nqr)\). At height one this recovers the three-prime squarefree formula considered by
\"Ozt\"urk \cite{ozt2}. At greater heights a repeated ternary coordinate
forces intersections. We count them directly. In Section~\ref{exclusive}
we characterize the divisor families in which every such intersection can
be avoided. The criterion also explains the transition between heights one
and two in Theorem~\ref{thm}.

\section{A three-level lower bound}

By the Chinese remainder theorem, each ternary residue is the base of a \(q\)-by-\(r\) grid. Write digits in order from least significant to most significant. At depth \(i=1,\ldots,a\) denote by \(C_i,X_i,Y_i,Z_i\) the chosen prefixes for \(3^i,3^iq,3^ir,3^iqr\). Over a leaf on which a prefix is active, it removes respectively a whole slice, one row, one column or one point. First remove the row and column of the moduli \(q,r\). The residual grid has \(A=q-1\) rows and \(B=r-1\) columns. The modulus \(qr\) can remove one further point.

At a leaf, let \(p,u,v,s\) count active prefixes of types \(C,X,Y,Z\). Define the slack \(\delta\) by expressing its uncovered count as
\[
                 (1-p)(AB-1)-Bu-Av-s+\delta .
\]
Each prefix family has \(M=\sum_{i=1}^a3^{a-i}\) incidences over the leaves with multiplicity. Summing all terms other than \(\delta\) gives \(L(AB-1)-M(A+B+1)=Lqr-n(q+r)+M\).

\begin{lemma}
If \(p\ge1\), then \(\delta=(p-1)(AB-1)+Bu+Av+s\).
If \(p=0\), then \(\delta\ge mk\) for every \(0\le m\le\min(u,A)\), \(0\le k\le\min(v,B)\).
\end{lemma}
\begin{proof}
A pure prefix covers the whole slice. Otherwise, any \(m\) active rows and \(k\) active columns together cover at most \(Bm+Ak-mk\) cells. Coincidences or lines outside the residual grid can only reduce the union. Other rows and columns cover at most \(B\) and \(A\) additional cells each. The root point and \(s\) other points cover at most \(1+s\) more.
\end{proof}

Write \(h_i=3^{a-i}\) for the number of leaves below a depth-\(i\) prefix. Every slack is nonnegative, proving the required lower bound at \(a=1\). For \(a\ge2\) consider the three first digits of \(C_1,X_1,Y_1\).

If \(C_1\) equals either of the other two, the slack is at least four on each of \(h_1\) leaves. If all three differ, \(C_2\) must meet an earlier pure, row or column prefix, contributing at least \(4h_2=h_1+h_2\). This uses \(A,B\ge4\).

The remaining possibility is \(X_1=Y_1=H\ne C_1\). The shared first digit contributes at least \(h_1\), which suffices for \(a=2\). For \(a\ge3\), consider \(C_2,X_2,Y_2\). A prefix under \(C_1\) adds at least four per leaf there. One under \(H\) increases the local minimum from one to at least two. Either gains the required \(h_2\). If all three are under the third first digit and two coincide, the gain there is again at least \(h_2\). If all three differ, every leaf now belongs to some earlier pure, row or column prefix. The class \(C_3\) then forces slack at least four on its cylinder, where at most one per leaf was previously charged. This gains at least \(3h_3=h_2\), proving the lower bound.

\section{Attaining all heights}

At \(a=1\) take \((C_1,X_1,Y_1,Z_1)=(0,1,2,1)\). At \(a=2\) take \((0,1,1,1)\) at the first level and \((20,21,22,21)\) at the second.
For \(a\ge3\) let \(b_i\) be the word consisting of \(i\) twos, including the empty word \(b_0\). Concatenation in the following table denotes a ternary word.

\begin{center}
\begin{tabular}{ccccc}\toprule
Depth \(i\)& \(C_i\)&\(X_i\)&\(Y_i\)&\(Z_i\)\\\midrule
1&0&1&1&1\\
2&20&10&21&21\\
\(i\ge3\)&\(b_{i-1}0\)&\(b_{i-1}1\)&\(21b_{i-3}0\)&\(b_{i-1}1\)\\\bottomrule
\end{tabular}
\end{center}

Give both root lines digit 0, the root point digits \((1,1)\), and every nonroot point digits \((2,2)\). Give each nonroot row digit 3 except \(X_2\), which takes 4 when \(a\ge3\). Give columns digit 3 at depths one and two and digit 4 thereafter.

The pure prefixes are disjoint and avoid every nonpure positive-depth prefix. The point prefixes are mutually disjoint and their grid coordinates avoid the lines. Nested row or column prefixes have different grid digits. Thus the slack is zero over pure prefixes and exactly \(uv\) on each remaining leaf. For \(a=1\) the row and column prefixes are disjoint. For \(a=2\) the only intersection is \(X_1\cap Y_1\). For \(a\ge3\) these are exactly \(X_1\cap Y_1\) and \(X_2\cap Y_1\): later columns lie under \(21\), away from the later rows under \(22\). Their total sizes are \(0,3,h_1+h_2\) in the respective regimes. This attains the lower bound and proves Theorem~\ref{thm}.

\section{When noncoprime classes can be separated}\label{exclusive}

Let \(\mathcal D\) be a finite collection of integers greater than one,
closed under taking divisors greater than one, and put \(N=\operatorname{lcm}\mathcal D\).
On the primes dividing \(N\) form the graph in which \(p\) and \(q\) are
adjacent if \(pq\in\mathcal D\). Let \(b_p=1+\deg(p)\) and let \(h_p\) be
the largest exponent of \(p\) in a modulus. Call an assignment
\emph{exclusive} if classes for distinct moduli with a common prime factor
are disjoint.

\begin{theorem}\label{ex}
An exclusive assignment exists exactly when \(p\ge b_p\) at every vertex
and \(h_p=1\) wherever \(p=b_p\).
For the full divisor family of \(N=\prod_{i=1}^k p_i^{a_i}\), this says
\(p_i\ge k\) for every \(i\), with \(a_i=1\) at equality.
\end{theorem}
\begin{proof}
The moduli \(p\) and \(pq\) for all its neighbors \(q\) have pairwise
gcd \(p\). Their classes must use \(b_p\) different first digits at \(p\).
If these exhaust the alphabet, every class modulo \(p^2\) meets one of
them. Divisor closure makes \(p^2\) compulsory whenever \(h_p\ge2\).

Conversely, label distinct digits at \(p\) by \(p\) and each neighbor.
When \(p>b_p\), reserve a further digit \(e_p\). For a nonempty prime
support \(S\) occurring in \(\mathcal D\), fix one cycle \(\sigma_S\) on
\(S\), allowing a one-cycle. For a modulus \(\prod_{p\in S}p^{a_p}\)
prescribe at \(p\) the word consisting of \(a_p-1\) copies of \(e_p\)
followed by the digit for \(\sigma_S(p)\). The successor belongs to
the local alphabet by divisor closure. Where no escape digit is
available the word has length one. The Chinese remainder theorem gives
a class with these prescriptions.

Two compatible words at a common prime have the same length and
terminal symbol. If two classes with intersecting supports meet, the
two successors agree on the intersection. Starting at any point of the
intersection and following either cycle then visits its entire support
inside the intersection. Hence the supports agree, and the lengths at
all their primes agree as well. These are the same modulus.
\end{proof}

For completeness we give the density achieved by this construction.
Let \(G\) be the graph on \(\mathcal D\) joining noncoprime pairs, and put
\[
 Z(T)=\sum_{J\subseteq T\ {\rm independent\ in}\ G}
                  (-1)^{|J|}\prod_{d\in J}d^{-1}.
\]
The independence-polynomial optimum for an exclusive assignment is prior
work \cite{shearer,schroeder}. Theorem~\ref{ex} determines exactly when
the hypothesis holds for divisor-closed families. Schroeder also gives a
sufficient condition for arbitrary moduli based on the number of moduli
through each prime. In a squarefree full family that count is \(2^{k-1}\);
the local alphabet in Theorem~\ref{ex} has size \(k\).

\begin{proof}[Proof of the density formula]
In the constructed assignment, an independent intersection has density
\(\prod_{d\in J}1/d\) by CRT and all other intersections are empty.
Inclusion--exclusion gives uncovered density \(Z(T)\).
It is positive for every \(T\). Indeed in each connected component on
\(m\) primes, the largest prime is greater than \(m\), so it has an escape
digit. Root a spanning tree there. Use only escape digits at the root
and at each other prime choose the digit of its tree parent as first
digit. A matched support would have to follow parent edges up to the
root, where no word matches.

For any assignment let \(H(T)\) be its uncovered density. Given
\(d\in T\), write \(T'=T\setminus\{d\}\) and \(U=T\setminus N_G[d]\).
The class for \(d\) is independent of the whole family on \(U\),
whose period is coprime to \(d\). Thus
\(H(T)\ge H(T')-H(U)/d\), while \(Z(T)=Z(T')-Z(U)/d\).
Induct on \(|T|\) to prove
\(H(T)/H(T')\ge Z(T)/Z(T')>0\). Multiplying earlier ratios along a
chain from \(U\) to \(T'\) gives \(H(U)/H(T')\le Z(U)/Z(T')\).
Substitution proves the induction step, starting with empty-set
density one. This is Shearer's ratio argument. Multiplication along
a full chain proves optimality.
\end{proof}

For the full divisor family set \(X_i=\sum_{e=1}^{a_i}p_i^{-e}\).
An independent collection partitions its union of prime supports into
blocks and chooses one exponent at each prime. Thus in the exclusive
range the complementary Bell expression of McNew and Setty \cite{ms} gives
\[
 u(N)/N=\sum_{I\subseteq[k]} b_{|I|}\prod_{i\in I}X_i,\qquad
 b_h=\sum_{\pi\text{ a partition of }[h]}(-1)^{|\pi|}.
\]
Here \(b_0=1\). In particular \(u(pqr)=pqr-pq-pr-qr+1\) for
three distinct odd primes. Theorem~\ref{thm} computes the precise excess
when this family loses exclusivity at the repeated prime 3.
The qualifications on the use of the Bell expression in general covering
problems are discussed by Gokalp \cite{gokalp}.

\section*{Verification and provenance}
A second lower-bound check enumerates only prefixes at depths \(1,\ldots,b\) with \(b=\min(a,3)\). If the truncated counts are \(p_0,u_0,v_0\), every descendant has slack at least \(15(p_0-1)+4(u_0+v_0)\) for \(p_0>0\), and at least \(u_0v_0\) for \(p_0=0\). In the latter case \(u_0,v_0\le3\) and a later pure prefix incurs at least \(4(u_0+v_0)\). Enumerating the \(729\) possible single-family profiles at depth three and the five pure-union shapes up to tree symmetry gives a minimum of 12. At depths one and two the minima are 0 and 3. The \href{https://github.com/F1Justin/MathLab/blob/a3262ddc9ccc11b0d07a98c2a6736934d4331417/research/phase-three/cover_defect.py}{verification program} also reconstructs the CRT classes and counts their union directly.
A second implementation obtains the same three minima with integer dynamic
programming. At a node it assigns each remaining depth/type label to one
of the three children, carrying the counts already active. At a leaf it
returns the lower bound above. Additivity across the children and induction
on the height give the exact minimum over all prefix prescriptions.
This computation uses no tree-isomorphism reduction. The written case
split proves the lower bound independently of either enumeration.
Lean checks the prefix separation and the cycle-support implication in
Theorem~\ref{ex}. The arithmetic reduction and the extremal counts have
written proofs. Chengyi Fang initiated, funded and directed the work and
is the contact for corrections. AI systems derived and independently
rechecked the arguments, wrote the programs and prepared the manuscript.
The sponsor has not independently checked the proofs.

\end{document}